\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=28mm,vmargin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,urlcolor=blue,citecolor=blue,linkcolor=blue]{hyperref}
\hypersetup{pdftitle={Two prime parameters for sparse reciprocal Fibonacci sums},pdfauthor={Xiru An}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ph}{\varphi}
\newcommand{\od}{\operatorname{odd}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\A}{\mathcal A}
\newcommand{\K}{\Q(\sqrt5)}
\newcommand{\code}[1]{\texttt{\small #1}}
\title{\vspace{-2em}Two prime parameters for sparse reciprocal\\ Fibonacci sums}
\author{Xiru An\quad\small\href{https://github.com/dawncx0825}{dawncx0825}}
\date{18 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a short arithmetic reduction for Erd\H{o}s problem 267.
In the signed Lambert expansion, membership of the sum in
$\K$ rules out an isolated discrepancy between two long coefficient blocks.
We test this obstruction at the first occurrence of a large odd prime power.
Two small prime parameters suffice to isolate the discrepancy, by a divisibility
identity involving three hits. Once the odd parts are bounded, comparing two
adjacent powers of two propagates the least available odd part.
This yields a description of the sums in the quadratic field and proves
irrationality for every fixed index ratio greater than one.
\end{abstract}

\section{The statement and the argument}
Let $F_0=0$, $F_1=1$, $F_{m+2}=F_{m+1}+F_m$. Write
$\A=\{n_0<n_1<\cdots\}\subset\Z_{>0}$ and suppose that
\begin{equation}\label{gap}
 n_{i+1}\ge c n_i\qquad(i\ge0),\qquad c>1 .
\end{equation}
Here $c$ is fixed and real. Put $S(\A)=\sum_{m\in\A}1/F_m$.
\begin{thm}\label{main}
Under \eqref{gap}, $S(\A)$ is irrational.
\end{thm}
This answers the main question of Erd\H{o}s and Graham \cite{EG,EP}.
Badea \cite{Ba} treats $c\ge2$. The full range $c>1$ has also been settled in Lean.
Our alternative proof uses a pair of small primes to bound the odd parts
of the indices, then propagates their eventual minimum across adjacent
two-adic levels. Removing the resulting orbit strictly raises the minimum.
This gives a finite descent and an explicit description of every sum in
the quadratic field. All steps needed for Theorem~\ref{main} are proved
here and formalized in Lean using Mathlib.

Call $\{m2^j:j\ge0\}$ a dyadic orbit. The argument gives a useful refinement.
\begin{thm}\label{structure}
Under \eqref{gap}, $S(\A)\in\K$ if and only if $\A$ is a disjoint union
of a finite set and finitely many dyadic orbits. With $h$ such orbits,
$S(\A)\in\Q-h\sqrt5/2$.
\end{thm}

\section{An isolated discrepancy}
Put $\ph=(1+\sqrt5)/2$ and $\rho=\ph^{-1}$. The conjugate of $\ph$ is
$-\rho$. Binet's formula gives
\[
 \frac{1}{\sqrt5 F_m}
 =\frac{\rho^m}{1-(-1)^m\rho^{2m}}
 =\sum_{j\ge0}(-1)^{mj}\rho^{(2j+1)m}.
\]
Write $b_m(u)=(-1)^{mj}$ if $u=(2j+1)m$ for an integer $j\ge0$, and
$b_m(u)=0$ otherwise. On nonnegative integers $b_m$ has period $4m$.
It vanishes unless $m\mid u$ and $v_2(m)=v_2(u)$ for $u>0$.
Set $C_u=\sum_{m\in\A} b_m(u)$. Absolute convergence follows by comparison
with $\sum_{m\ge1}\rho^m/(1-\rho^2)$. Hence
\[
 V:=S(\A)/\sqrt5=\sum_{u\ge0} C_u\rho^u,\qquad
 |C_u|\le\#(\A\cap[1,u])=O_c(\log(2+u)).
\]

\begin{lem}[Window rigidity]\label{window}
If $V\in\K$, then for all sufficiently large integers $w$, the following
holds. Suppose $x,y\ge w$, $\max(x,y)+w+1<2^{w^5}$ and
$C_{x+r}=C_{y+r}$ for $0<|r|\le w$. Then $C_x=C_y$.
\end{lem}
\begin{proof}
Take $b\in\Z_{>0}$ with $bV\in\Z[\ph]$. For $N\ge0$ let
\[
 R_N=\sum_{j\ge0} C_{N+j}\rho^j,\qquad
 bR_N=A_N+B_N\ph.
\]
From $R_{N+1}=\ph(R_N-C_N)$ and $\ph^2=\ph+1$ we obtain the
integer recurrence
\[
 (A_{N+1},B_{N+1})=(B_N,A_N+B_N-bC_N).
\]
Write $T_N=A_N-B_N\rho$. Then $T_{N+1}=-\rho(T_N-bC_N)$.
For $N\le 2^{w^5}$, there are $O_c(w^5)$ indices up to $N$ and at
most $j$ more up to $N+j$. Summing $(O_c(w^5)+j)\rho^j$ bounds
$|R_N|$ by $O_c(w^5)$. Iterating the contraction for $T_N$ bounds
$|T_N|$ by $O_{c,b,V}(w^5)$ on the same interval.

Agreement to the left gives $R_{x-w}-R_{y-w}=\rho^w(R_x-R_y)$.
If this difference is nonzero, its scaled norm
\[
 b(R_{x-w}-R_{y-w})(T_{x-w}-T_{y-w})
\]
is a nonzero integer since the norm of $A+B\ph$ is $A^2+AB-B^2$.
Its absolute value is $O_{c,b,V}(w^{10}\rho^w)<1$ for large $w$.
Thus $R_{x-w}=R_{y-w}$ and $R_x=R_y$. Agreement to the right now gives
$|C_x-C_y|=\rho^{w+1}|R_{x+w+1}-R_{y+w+1}|<1$, as required.
\end{proof}

\section{The two parameters}
We give the finite calculation separately. A hit at offset $r$ means that
a modulus divides a center plus $r$. This necessary condition for a nonzero
coefficient suffices for the sieve.

\begin{lem}\label{sieve}
Let $a,X,T,w$ be positive integers with $wT^2<a$. Let $A$ be a finite set
of integers $m\ge a$, and $P$ a set of odd primes at most $T$ with
$|P|>2|A|(2w+1)$. Suppose that
\[
 m\nmid at+Xs\qquad(m\in A,\ m\le aT,\ s,t\in P).
\]
There are $s,t\in P$ such that, for every $m\in A$ and $|r|\le w$,
\[
 m\nmid at+Xs+r,\qquad
 m\nmid at+r\quad\text{unless }(m,r)=(a,0).
\]
\end{lem}
\begin{proof}
Fix $m,r$. Call a row $s$ crowded if there are distinct $t,u\in P$
with $m\mid at+Xs+r$ and $m\mid au+Xs+r$.
For $r=0$ no row is crowded. Indeed, small moduli are excluded by
hypothesis, and for $m>aT$ one cannot have $m\mid a(t-u)$.
For $r\ne0$ a crowded row precludes a hit $az+Xv+r$ in any other row $v$.
To see this, subtract the first two hits to get $m\mid a(t-u)$.
The combination $s(az+Xv+r)-v(au+Xs+r)$ shows that
$m\mid a(sz-vu)+r(s-v)$. Multiplication by $t-u$ gives
\[
                  m\mid r(t-u)(s-v).
\]
The integer on the right is nonzero and has absolute value at most
$wT^2<m$. Thus each pair $(m,r)$ costs at most one crowded row.
Choose $s$ outside them all.

At this $s$, each right-hand condition excludes at most one $t$.
On the left, two hits $at+r,au+r$ give $m\mid r(t-u)$ by cross
multiplication, impossible for $r\ne0$. For $r=0$ and $m>a$,
two distinct primes would give $m\mid a\gcd(t,u)=a$.
At most $2|A|(2w+1)$ multipliers are therefore excluded.
\end{proof}

\begin{prop}\label{odd}
If $V\in\K$, the odd parts $\od(m)=m/2^{v_2(m)}$ for $m\in\A$
divide a common positive odd integer.
\end{prop}
\begin{proof}
Suppose an odd prime $p$ sets a record at $a\in\A$, in the sense that
$e=v_p(a)>0$ and $v_p(m)<e$ for every $m\in\A$ below $a$.
We show that $a$ is bounded independently of $p,e$.
Write $2^{4w}\le a<2^{4w+4}$ and $T=2^w$. We may assume $w$ arbitrarily
large. In particular $wT^2<a$. Put
\[
 X=\lcm\{4m:m\in\A,\ m\le aT,\ v_p(m)<e\},
 \qquad U=aT+XT+w+1,
\]
where the empty least common multiple is one.
Since $p$ is odd, $v_p(X)<e$. There are $O_c(w)$ factors of size at most
$4aT$, so $\log X=O_c(w^2)$ by the product bound. Thus $U<2^{w^5}$
for large $w$. Take
\[
 A=\{m\in\A:m\le U,\ 4m\nmid X\},\qquad
 P=\{\ell\le T:\ell\text{ prime},\ \ell\ne2,p\}.
\]
We have $a\in A$, $\min A=a$ and $|A|\le w^6$ for large $w$ by
\eqref{gap}. The elementary estimate
$\pi(T)\log T\ge T\log 2-\log(T+1)$
(\code{Chebyshev.pi\_ge} in \cite{M}) gives $|P|>2|A|(2w+1)$.
If $m\in A$ and $m\le aT$, then $p^e\mid m$, but $p^e\nmid at+Xs$
for $s,t\in P$, since $p^e\mid a$ and $p\nmid s$.

Apply Lemma~\ref{sieve}, taking $x=at$ and $y=at+Xs$.
For $m\in\A$ above $U$, both windows miss all positive multiples of $m$.
For $4m\mid X$, periodicity gives agreement throughout.
All other indices belong to $A$, so the only surviving difference is
$b_a(x)=\pm1$ at the center on the left, since $t$ is odd.
This contradicts Lemma~\ref{window}.

Only finitely many positions can therefore set odd-prime records.
The odd part of the product of the indices in a sufficiently long initial
segment is a common multiple, since every larger valuation would have a
first occurrence.
\end{proof}

\section{Propagation and deletion}
\begin{prop}\label{orbit}
If $V\in\K$, then $\A$ contains a dyadic orbit with even root $m$.
All sufficiently large members of $\A$ have odd part at least $\od(m)$.
\end{prop}
\begin{proof}
Let $L$ be the odd common multiple from Proposition~\ref{odd}.
Choose $W\ge4$ so large that Lemma~\ref{window} applies for every $w\ge W$
and $2^w L(1+L^2)+w+1<2^{w^5}$. The orders $v_2(m)$ are unbounded
since $\A$ is infinite and all odd parts are at most $L$. Among indices
of order at least $W$, let $d$ be the least odd part.
Whenever $x=2^w d\in\A$ with $w\ge W$, compare
\[
                    x\quad\text{and}\quad y=x(1+L^2).
\]
Since $L^2\equiv1\pmod4$, their two-adic orders are $w$ and $w+1$.
For $v_2(m)\le w-2$ we have $4m\mid xL^2$, so the $m$-components agree.
Every remaining $m$ is divisible by $2^{w-1}>w$, as are both centers.
Thus all off-center contributions of these remaining indices vanish.

The odd part of any index contributing at either center divides $d$. It divides $L$ and divides the center, and $\gcd(L,1+L^2)=1$.
Its order equals that of the center. Minimality forces its odd part to
equal $d$. Hence $C_x=b_x(x)=1$, while the only possible contributor
at $y$ is $2x$. Lemma~\ref{window} forces $2x\in\A$.
Iterating from a minimizing index gives the orbit with even root $m$.
Every index of order below $W$ is less than $2^W L$, so the asserted
eventual lower bound follows.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{main} and \ref{structure}]
For an even positive integer $m$, put $D_m=\sqrt5/(\ph^m-1)$.
Since $\ph^m-\ph^{-m}=\sqrt5 F_m$, subtraction gives
\[
 \frac1{F_m}=D_m-D_{2m},\qquad
 2F_m(D_m+\sqrt5/2)=\ph^m+\ph^{-m}+2=2F_{m+1}-F_m+2.
\]
As $D_{2^jm}\to0$, the orbit sum is $D_m\in\Q-\sqrt5/2$.
For an odd root, separate its first term and apply the even case.

Suppose $S(\A)=r+s\sqrt5$ for $r,s\in\Q$. Fix $L$ from
Proposition~\ref{odd}. All subsets inherit the odd-part bound $L$ and
all infinite subsets inherit \eqref{gap}. Delete the orbit given by
Proposition~\ref{orbit}. The remainder has sum in $\K$ with radical
coefficient $s+1/2$. Each index at least $m$ with odd part $\od(m)$
is a power of two times $m$, hence has been deleted.

More precisely, let $t$ be any eventual lower bound for the odd parts,
initially zero. The removed orbit contains arbitrarily large indices, so
$\od(m)\ge t$. By Proposition~\ref{orbit} the remaining odd parts are
eventually at least $\od(m)+1\ge t+1$. This can happen only finitely
often while the remainder is infinite, since $t\le L$. Thus after
$h\ge1$ deletions the remainder is finite and has rational sum.
It follows that $s=-h/2<0$, proving Theorem~\ref{main}. Conversely,
summing any such disjoint decomposition gives precisely the asserted
form in Theorem~\ref{structure}.
\end{proof}

\section{Formal correspondence and attribution}
The Lean 4 proof of Theorem~\ref{main} has two entry points.
The real version is \code{JSP230.real\_gap}.
The quotient version is \code{JSP230.erdos\_267}.
The latter follows the main declaration of \cite{FC}.
A denominator zero makes the Lean quotient zero and contradicts $c>1$.
Conversely one can choose a rational strictly between $1$ and any real
gap constant. The separate density question $n_k/k\to\infty$ is outside
the theorem. Lean also proves the necessary condition $s<0$ for $S=r+s\sqrt5$
with rational $r,s$. The full decomposition in Theorem~\ref{structure}
is stated only in the paper.

The table lists the principal declarations in the namespace \code{JSP230}.
\begin{center}
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}ll@{}}
\hline
Proof step & Lean declarations \\
\hline
Series and lattice recurrence & \code{row}, \code{array}, \code{walk} \\
Lemma~\ref{window}, uniform window size & \code{norm\_min}, \code{rigidity} \\
Lemma~\ref{sieve}, exclusion and counting & \code{no\_rectangle}, \code{isolate} \\
Proposition~\ref{odd}, prime powers & \code{no\_record}, \code{common\_odd\_multiple} \\
Proposition~\ref{orbit}, propagation & \code{double\_step}, \code{extract} \\
Orbit sum and descent & \code{ray\_sum}, \code{remove\_ray}, \code{descend} \\
Main result & \code{negative\_radical}, \code{irrational}, \code{gap\_iff} \\
\hline
\end{tabular}
\end{center}
Xiru An initiated and directed this project. OpenAI Codex developed the
alternative arguments, implemented the formalization and prepared the
manuscript. The formalization builds directly from Mathlib. The
\href{https://github.com/dawncx0825/jsp-000230-erdos-267/blob/main/ATTRIBUTION.md}{project contribution record}
documents the origin of the signed expansion and norm argument.

\end{document}